\def\LUTitle{Uniform relations for square-zero pairs and length bounds for two parabolics}
\def\LUSubject{Polynomial constraints, multiplicities and rational denominators}
\def\LUDisplay{Uniform relations for square-zero pairs and length bounds for two parabolics}
\def\LUNumber{II}
\def\LURunning{UNIFORM RELATIONS}
\def\LUKeywords{polynomial identities, unipotent units, uniform relations, free groups, word length}

\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=25mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage[final]{microtype}
\usepackage{xcolor,titlesec,booktabs,array,enumitem,fancyhdr}
\definecolor{ink}{HTML}{142F44}
\definecolor{teal}{HTML}{056B68}
\definecolor{body}{HTML}{182734}
\definecolor{slate}{HTML}{446179}
\definecolor{rulecolor}{HTML}{C5D7DA}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdfauthor={Ziheng Wang},
  pdftitle={\LUTitle},
  pdfsubject={\LUSubject},
  pdfkeywords={\LUKeywords}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\headrulewidth}{.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{teal}{\thesection}}{.55em}{}
\titlespacing*{\section}{0pt}{15pt}{8pt}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\textcolor{teal}{\thesubsection}}{.6em}{}
\titlespacing*{\subsection}{0pt}{11pt}{5pt}
\titleformat{\paragraph}[runin]{\sffamily\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{7pt}{.5em}
\newtheoremstyle{lu}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{lu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\code}[1]{\textcolor{ink}{\texttt{#1}}}
\newcommand{\chapterline}{{\color{teal}\rule{\linewidth}{1.25pt}}\par}
\newcommand{\minorheading}[1]{\par\medskip\noindent\textsf{\textbf{\color{teal}#1}}\par\nobreak\smallskip}

\newcommand{\LUProject}{https://github.com/wingsyuyi-satori/math-research}
\newcommand{\articlefront}{%
\color{body}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\sffamily\bfseries\small\color{teal}PREPRINT\hfill 16 DECEMBER 2026}\par
\noindent\chapterline
\vspace{6mm}
\noindent{\raggedright\sffamily\bfseries\fontsize{25}{29}\selectfont\color{ink}\LUDisplay\par}
\vspace{4mm}
\noindent{\sffamily\bfseries\large\color{ink}Ziheng Wang\par}
\vspace{3mm}
\noindent{\sffamily\color{slate}Relations in two-parabolic groups\enspace
\textperiodcentered\enspace Paper \LUNumber\par}
\minorheading{Abstract}
\noindent\ignorespaces}
\newcommand{\articlelinks}{%
\par\medskip
\noindent{\sffamily\bfseries\small\color{ink}Keywords}\enspace
{\small\LUKeywords}\par
\minorheading{Verification and related papers}
\noindent
The \href{\LUProject/tree/main/uniform-relations}{Lean project for this paper}
covers the laws and the quantitative bounds. The rational interval
criterion comes from \href{https://hexagonmath.org/2612.01692v1}{Paper I}.

\noindent
\href{\LUProject/blob/main/uniform-relations/THEOREMS.md}{Theorem index}\enspace
\textperiodcentered\enspace
\href{\LUProject/blob/main/uniform-relations/lean/CheckVolumeTwo.lean}{Lean audit}\enspace
\textperiodcentered\enspace
\href{\LUProject/blob/main/uniform-relations/README.md}{Reproduction instructions}
\vfill
\noindent{\color{rulecolor}\rule{\linewidth}{.6pt}}\par
\noindent{\small OpenAI Codex provided substantial assistance with derivation,
formalization, testing and writing. This preprint has not been peer reviewed.}
\clearpage}
\begin{document}
\articlefront
Let \(x,y\) be square-zero elements of an associative ring with
identity and let \(Z=xy+yx\). Given a nonzero \(P\in\Z[T]\) and
\(m\ge1\), we ask for one nonempty freely reduced word that evaluates to the identity
on \(1+x,1+y\) in every such ring satisfying \(P(Z)^m=0\).
We show that this is equivalent to the existence, at each complex
root \(q\) of \(P\), of a relation on the two elementary shears
with lower parameter \(q\) and upper parameter one. For fixed
\(P\ne\pm1\) passing this test the shortest uniform relation has
length \(\Theta_P(m)\).

For individual rational parameters \(s/t\) in lowest terms,
\(0<|s|<4t\), we also give upper bounds in terms of the prime
factorization of \(t\). In particular a relation of letter length
at most
\[
      2^{(c+o(1))\sqrt t},\qquad
      c=\tfrac78\bigl(\log_2(7/3)+\ln2\bigr)
\]
exists uniformly in the numerator.

\minorheading{Reading guide}
\noindent See Theorem~\ref{sim:joint} for a single relation at many parameters,
Theorem~\ref{un:law} for split constraints, Proposition~\ref{un:poly}
for general polynomials, Theorem~\ref{un:growth} for growth in \(m\),
and Theorems~\ref{qt:uniform} and~\ref{qt:finite}
for the separate estimates at rational arguments.
\articlelinks

\section{The rational input}

For \(q\in\C\) put
\[
 A_q=L(q)=\begin{pmatrix}1&0\\q&1\end{pmatrix},\qquad
 B=U(1)=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \Gamma_q=\langle A_q,B\rangle.
\]
The letters \(a,b\) denote abstract free generators with these respective
images. In this paper a relation means a nonempty freely reduced word
with value \(I\). The projective convention also allows \(-I\).
At \(q=0\), the marked pair has a relation and its image is cyclic.
For nonzero \(q\) the generators do not commute, so freeness of the
image would imply that they form a basis, by the Hopf property of
finitely generated free groups. Inverting the first generator takes
\(q\) to \(-q\).

We recall the rational Lyndon--Ullman theorem in the form used here.
The counting argument, a proof in Lean and two matrix normalizations
are available in \cite{lu}. The same criterion follows from
\href{https://hexagonmath.org/2612.01692v1}{Paper I, Theorem 2.1},
with \(X=A_q\) and \(Y=B\).

\begin{corollary}[Rational interval]\label{rel:rational}
For a rational \(q\) there is a relation on the marked pair
\(A_q,B\) if and only if \(|q|<4\).
\end{corollary}
\begin{proof}
For \(0<|q|<4\) use \cite{lu}. At \(q=0\) use the letter \(a\).
For \(|q|\ge4\), diagonally conjugate the two shears to parameters
of absolute value \(\sqrt{|q|}\). Every nonzero power of the upper
shear takes \(|x|<1\) into \(|x|>1\) on the real projective line,
and the lower shear has the reverse property. Ping-pong applies.
\end{proof}
\subsection{The two recurrences}
The following notation and elementary trace calculation are also
used in the companion paper on short relations.

Use the indexing of Choi, Jo, Kim and Lee \cite[Definition 2.1]{cjkl}.
For \(\mathbf n=(n_1,\ldots,n_k)\) with all \(n_i\in\Z\setminus\{0\}\),
put \(K_{-1}=0,\ K_0=1\) and
\[
 K_j(X)=n_j X K_{j-1}(X)-K_{j-2}(X).
\]
Thus \(K_j=s^{\mathbf n}_{j+1}\) in their notation. It has degree \(j\)
and leading coefficient \(\prod_{i=1}^j n_i\). Its parity is \(j\bmod 2\).
For computation without adjoining a square root use
\[
 D_{-1}=0,\quad D_0=1,\qquad
 D_j(q)=
 \begin{cases}
  n_j D_{j-1}(q)+D_{j-2}(q)&j\text{ odd},\\
  n_j q D_{j-1}(q)+D_{j-2}(q)&j\text{ even}.
 \end{cases}
\]
If \(u^2=-q\), induction gives
\begin{equation}\label{co:change}
 K_{2l}(u)=(-1)^l D_{2l}(q),\qquad
 K_{2l+1}(u)=(-1)^l u D_{2l+1}(q).
\end{equation}
We write \(D(\mathbf n;q)\) for the terminal value and
\(\|\mathbf n\|_1=\sum_i|n_i|\). A syllable is a maximal run of powers
of the same generator in a freely reduced word. Let \(\sigma(w)\) count
these runs and \(|w|\) count individual signed letters.
\subsection{A degree obstruction from the trace}

Let \(M_w(T)\in\SL(\Z[T])\) be the generic matrix of a word, with
\(a\mapsto L(T)\), \(b\mapsto U(1)\). Here and below
\(L(t)=\left(\begin{smallmatrix}1&0\\t&1\end{smallmatrix}\right)\) and
\(U(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\).

\begin{proposition}\label{tr:degree}
Suppose \(w\) is a nonempty reduced word involving both generator types
after cyclic reduction and combining its end syllables. Suppose also that
all entries of \(M_w-I\) are divisible in \(\Q[T]\) by a nonzero
polynomial \(P\) with \(P(0)\ne0\). Then
\[
                    \sigma(w)\ge4\deg P+2 .
\]
In particular a nonzero algebraic relation parameter of degree \(d\)
requires at least \(4d+2\) syllables in every relation. If \(q=s/t\)
in lowest terms is a nonzero rational relation parameter, the product
of the exponents of the cyclically combined relation is divisible by \(t^2\).
\end{proposition}
\begin{proof}
Conjugation and free reduction preserve trace. The cyclically combined
word has \(2h\le\sigma(w)\) syllables. Rotate to
\(a^{i_1}b^{j_1}\cdots a^{i_h}b^{j_h}\). In each pair the coefficient
of \(T\) is
\(\left(\begin{smallmatrix}0&0\\i_\nu&i_\nu j_\nu\end{smallmatrix}\right)\).
The trace of the product of these coefficients is
\(\prod_\nu i_\nu j_\nu\ne0\). Thus
\(\operatorname{tr}(M_w)-2\) has degree \(h\).
The identity
\(\operatorname{tr}(M_w)-2=-\det(M_w-I)\)
gives a factor \(P^2\), while evaluation at zero gives the independent
factor \(T\). This proves \(h\ge 2\deg P+1\).
For a relation at an algebraic number take its minimal polynomial.
For a rational number Gauss's lemma gives divisibility in \(\Z[T]\)
by \((tT-s)^2\), including the asserted divisibility of leading
coefficients.
\end{proof}

The degree bound is attained for infinitely many degrees. If \(p\) is
an odd prime, set \(q=2+2\cos(\pi/p)\). Its degree is \((p-1)/2\)
since it generates the maximal real subfield of the \(p\)th cyclotomic
field. The eigenvalues of \(A_qB^{-1}\) are \(-\exp(\pm\pi i/p)\).
Its \(p\)th power is \(I\), giving exactly \(2p=4d+2\) syllables.
This family also satisfies \(q=4\cos^2(\pi/(2p))\).
\section{One word for many parameters}\label{sim:sec}

Write \(P_S(T)=\prod_{q\in S}(T-q)\) for a finite set \(S\) of
nonzero rational numbers in \((-4,4)\). We work with the polynomial
matrix \(M_w\) of Proposition~\ref{tr:degree}. A matrix congruence
over \(\Q[T]\) means divisibility in every entry. Our commutator is
\([x,y]=xyx^{-1}y^{-1}\).

\begin{lemma}[Choosing endpoints]\label{sim:frame}
Given a nonempty reduced word \(w\) and a signed letter \(s\),
there is a two-letter word \(t\) beginning with \(s\) for which
\(twt^{-1}\) is reduced as written. If two words are conjugated in
this way using \(s=a,b\), their commutator is reduced as written
and starts with \(a\) and ends with \(b^{-1}\).
\end{lemma}
\begin{proof}
In \(t=sz\), exclude \(s^{-1}\), the inverse of the first letter
of \(w\), and the last letter of \(w\) from the choices for \(z\).
At most three letters have been excluded. In the commutator all
three internal junctions have different generator types.
\end{proof}

\begin{theorem}[Simultaneous relations with multiplicities]\label{sim:joint}
For each \(m\ge1\) there is a nonempty reduced word \(w\) with
\[
                        M_w\equiv I\pmod {P_S^m}.
\]
For the odd list of length \(2l+1\) extracted from this same word,
all digits are nonzero, \(l\ge2\), and
\begin{equation}\label{sim:pull}
 \begin{aligned}
     P_S(-X^2)^m&\mid K_{2l+1}(X),\\
     P_S(-X^2)^m&\mid K_{2l}(X)-(-1)^l .
 \end{aligned}
\end{equation}
Both divisibilities hold over \(\Q[X]\). At each of the two square
roots of \(-q\), for every \(q\in S\), both polynomials on the right
have order at least \(m\).
\end{theorem}

\begin{proof}
A relation at \(q\) gives the entrywise factor \(T-q\).
Conjugation preserves a matrix congruence to the identity.
If \(X_0\equiv I\bmod f,\ Y_0\equiv I\bmod g\), then
\[
 [X_0,Y_0]-I =
 \big((X_0-I)(Y_0-I)-(Y_0-I)(X_0-I)\big)X_0^{-1}Y_0^{-1}
 \equiv0\pmod {fg}.
\]
Use Lemma~\ref{sim:frame} at each binary combination of individual
relations from Corollary~\ref{rel:rational}. Include a relation at \(1\)
as an auxiliary leaf and use at least two leaves, duplicating one if
needed. We get a word for the full product. Combining it with itself
repeatedly raises the order to a power of two at least \(m\).
The resulting word starts with \(a\) and ends with \(b^{-1}\).

For a word with these endpoints the extracted list consists of all
syllables after the first. The first row is unchanged when the initial
lower power is removed. Applying \eqref{co:change} to this row gives
the polynomial identities
\[
 \begin{aligned}
 K_{2l+1}(X)&=(-1)^l X\,(M_w(-X^2))_{12},\\
 K_{2l}(X)&=(-1)^l (M_w(-X^2))_{11}.
 \end{aligned}
\]
This proves \eqref{sim:pull}. The auxiliary point \(1\) ensures the
length claim even for the empty set. Neither polynomial on the right
of \eqref{sim:pull} is identically zero, by its leading coefficient.
\end{proof}

\subsection{Optimal order of growth in the multiplicity}

For fixed nonempty \(S\), let \(L_S(m)\) be the minimum ordinary
length of a nonempty reduced word satisfying the matrix congruence
in Theorem~\ref{sim:joint}. The preceding construction by repeated
commutators would cost quadratic length in \(m\). A special property
of a shear makes linear length possible.

\begin{theorem}\label{sim:linear}
For any initial relation \(u\) with \(M_u\equiv I\bmod P_S\) that is
nonempty and reduced, and for every \(m\ge1\), we have
\[
                4m|S|+2\ \le\ L_S(m)\ <\ 8m(|u|+5).
\]
The upper bound can be attained as an inequality with a word that
also supplies the two simultaneous polynomial congruences
\eqref{sim:pull}. In particular \(L_S(m)=\Theta_S(m)\).
\end{theorem}
\begin{proof}
The lower bound is Proposition~\ref{tr:degree}. A pure conjugate of a
power cannot be a relation at a nonzero point. For the upper bound,
conjugate \(u\) using Lemma~\ref{sim:frame} with first letter \(a\),
obtaining \(v_0\). Set \(v_{j+1}=v_j b v_j^{-1}\).
Each \(v_j\) begins with \(a\), ends with \(a^{-1}\), and is reduced
as written. Let \(c_j\) be the lower left entry of \(M_{v_j}\).
For any determinant-one matrix \(V\) with first column \((x,c)^t\),
\begin{equation}\label{sim:square}
 V B V^{-1}=\begin{pmatrix}1-xc&x^2\\-c^2&1+xc\end{pmatrix}.
\end{equation}
Thus \(c_{j+1}=-c_j^2\), so \(P_S^{2^j}\mid c_j\).
Modulo this power the matrix of \(v_{j+1}\) is upper unipotent.
It commutes with \(B\) in the quotient ring, hence
\(w_j=[v_{j+1},b]\) satisfies the matrix congruence of order \(2^j\).
It is reduced with the endpoints used in Theorem~\ref{sim:joint}.
We have exactly
\[
      |v_j|+1=2^j(|u|+5),\qquad |w_j|=4\cdot2^j(|u|+5).
\]
Take \(m\le2^j<2m\). The same first-row argument proves
\eqref{sim:pull} for \(w_j\).
\end{proof}

For different orders \(m_q\ge1\) at the points of \(S\), one may
take \(m=\max_q m_q\). The lower bound becomes
\(4\sum_{q\in S}m_q+2\). A balanced binary tree with \(D\) leaves,
padding to a power of two smaller than \(2D\) when necessary,
gives a word for the distinct points of length at most
\(4D^2(L+6)\) if the individual lengths are at most \(L\).
Indeed a merge of two words of length at most \(l\) costs at most
\(4l+16\). A single leaf needs no merge.

\subsection{A second operation on the integer list}

There is a construction intrinsic to the continuants. For a list
\(\mathbf n\) of odd length \(k\), let
\[
 F(\mathbf n)=(n_1,\ldots,n_k,1,-n_k,\ldots,-n_1),\qquad
 R(X)=\prod_{j=1}^k\begin{pmatrix}n_jX&-1\\1&0\end{pmatrix}.
\]
The first row of \(R\) is \((K_k,-K_{k-1})\). The matrix for the
reversed negative list is \((-1)^k R^t\). Multiplying and using
\(\det R=1\) yields
\[
 K_{F(\mathbf n)}=-XK_k^2,\qquad
 K_{\mathrm{prev},F(\mathbf n)}+1=X K_k R_{21}.
\]
Here the second polynomial uses all but the last digit.
Every fold doubles the multiplicity of each nonzero root and doubles
the length plus one. After \(j+1\) folds, the multiplicities for the
two displayed vanishing conditions are at least \(2^{j+1}\) and \(2^j\)
at every original root. The matrix construction above has the additional
feature of controlling the entire word before extracting its list.
\section{A uniform law for square-zero pairs}\label{un:sec}

Here a ring is associative with identity. It may have torsion or zero
divisors, and its additive rank is unrestricted. For \(x^2=y^2=0\)
the elements \(1+x,1+y\) are units with inverses \(1-x,1-y\).
Write \(w(x,y)\) for the value of a word at these two units, in that
order, and put
\[
                           Z=xy+yx=(x+y)^2 .
\]
Then \(Z\) commutes with \(x\) and \(y\). Thus polynomial arithmetic
in \(Z\) is central in the subring they generate.

For a list \(S\) of rationals, possibly with repetitions and zeros, set
\[
     f_q(T)=tT-s\quad(q=s/t\text{ reduced},\ t>0),\qquad
     F_S(T)=\prod_{q\in S} f_q(T).
\]
The integral factors matter because a denominator need not be invertible
in the ring.

\begin{theorem}[Uniform law]\label{un:law}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Every \(q\) in \(S\) satisfies \(|q|<4\).
\item There exists a nonempty reduced word \(w\) such that for every ring
and all \(x,y\) in it,
\[
 x^2=y^2=0,\quad F_S(xy+yx)=0
             \quad\Longrightarrow\quad w(x,y)=1 .
\]
\end{enumerate}
The word is chosen before the ring, the dimension and the elements.
\end{theorem}

\begin{proof}
For every word \(v\) there are four polynomials \(l,u,d,e\in\Z[T]\)
independent of the ring such that
\begin{equation}\label{un:form}
       v(x,y)=1+x\,l(Z)+y\,u(Z)+xy\,d(Z)+yx\,e(Z).
\end{equation}
They start at zero for the empty word. Left multiplication by \(1\pm x\)
changes the four polynomials to
\[
           (l\pm(1+Te),\,u,\,d\pm u,\,e),
\]
since \(xyx=xZ\). The other generator gives
\((l,u\pm(1+Td),d,e\pm l)\).
On the standard pair \(x=T E_{21},\ y=E_{12}\) the formula gives
\[
       M_v(T)=\begin{pmatrix}1+Te(T)&u(T)\\T l(T)&1+Td(T)\end{pmatrix}.
\]
For a nonzero \(q\) in (i), take a relation at \(q\). All four
polynomials vanish there. The primitive linear polynomial \(f_q\)
divides each of them by Gauss's lemma. For \(q=0\) the reduced word
\([[a,b],a]\) has all four polynomials divisible by \(T\).
Indeed modulo \(Z=0\) the commutator of the two units is
\(1+xy-yx\), which commutes with both, since every triple product
in \(x,y\) vanishes. The same conclusion for the four constant terms
follows by the displayed polynomial recursion.

For a single factor we have obtained
\(v(x,y)-1=D f_q(Z)\) in the subring generated by \(x,y\).
Conjugation preserves the divisibility. If two words have differences
from \(1\) divisible by \(f(Z)\) and \(g(Z)\), the commutator identity
in Theorem~\ref{sim:joint} gives a difference divisible by \(f(Z)g(Z)\)
using centrality in that subring. Apply Lemma~\ref{sim:frame} before
each merge. This proves (ii) by induction, allowing repeated factors.
For the empty list the condition forces \(1=0\), so any single letter
works.

Conversely, for each \(q\) in \(S\), take the ring of real matrices
of order two and \(x=q E_{21},\ y=E_{12}\). Then \(Z=qI\), so (ii)
gives a relation at \(q\). The rational interval criterion
in Corollary~\ref{rel:rational} implies (i), with the zero case automatic.
\end{proof}

\subsection{Matrix parameters and arbitrary polynomial constraints}

For \(V\) finite-dimensional over a field of characteristic zero,
consider endomorphisms \(x,y\) as above. If \(Z\) has split rational
spectrum, the two units freely generate a free group of rank two
if and only if some eigenvalue of \(Z\) has absolute value at least
\(4\). Indeed Cayley--Hamilton gives Theorem~\ref{un:law} in the
small-spectrum case. For a nonzero eigenvalue \(\lambda\), the
\(\lambda\)-eigenspace is invariant under both operators. On it
\(xy/\lambda\) and \(yx/\lambda\) are complementary idempotents.
There is a nonzero \(v\) in the image of \(yx\), since otherwise
\(xy=\lambda I\) there, impossible for a square-zero \(x\).
The vectors \(v,xv/\lambda\) are independent, and on their span the
pair is \(x=\lambda E_{21},\ y=E_{12}\). Hence a free eigenvalue
rules out a relation. The abstract two-generator group is also
nonfree whenever there is a relation and the units do not commute,
by the Hopf property.

For example, take rectangular matrices \(X,Y\) of complementary sizes
and the two units
\[
        \begin{pmatrix}I&X\\0&I\end{pmatrix},\qquad
        \begin{pmatrix}I&0\\Y&I\end{pmatrix}.
\]
Their parameter is \(\operatorname{diag}(XY,YX)\).
The criterion applies if all its eigenvalues are rational, without any
diagonalizability assumption. It includes opposite shears with an
arbitrary rational Jordan matrix as a parameter. If \(r>0\) is the
largest absolute eigenvalue, the least positive integer \(k\) for which
the first unit and the \(k\)th power of the second form a free pair is
\(\lceil4/r\rceil\), since \((1+y)^k=1+ky\). If all the eigenvalues
are zero, no such \(k\) exists.

The eigenvalue reduction for square-zero pairs in characteristic zero
is classical. In particular Gon\c{c}alves and del R\'io
\cite[Theorem 1.1]{gdr} treat the transcendental and algebraic cases
of \(xy\). The nonzero eigenvalues above agree with those of \(xy\)
as sets. Our rational threshold uses Corollary~\ref{rel:rational}.
The uniform law of Theorem~\ref{un:law} has a different quantifier order
and allows arbitrary characteristic. The following extension clarifies
the role of a nonsplit polynomial.

\begin{proposition}\label{un:poly}
Let \(P\in\Z[T]\) be nonzero. A single nonempty reduced word works
for all square-zero pairs in all rings subject to \(P(xy+yx)=0\)
if and only if every complex root of \(P\) is a relation parameter
for the marked pair, with zero included.
\end{proposition}

\begin{proof}
Necessity follows from the standard pair over \(\C\). For sufficiency
write \(P=cP_0\) with \(c\) a positive integer and \(P_0\) primitive.
For each nonzero root use its primitive irreducible factor instead of
\(f_q\) in the proof of Theorem~\ref{un:law}. The four polynomials
in \eqref{un:form} vanish there, hence are divisible in \(\Z[T]\)
by this factor. Use the same word as before for the factor \(T\).
Merging with multiplicities gives a word \(v\) for which
\(v(x,y)-1=D P_0(Z)\). If \(P_0\) is constant, use any single letter.
In every ring under consideration \(c(v(x,y)-1)=0\). This property
survives conjugation. Conjugate \(v\) so that it starts with \(a\)
and ends with \(a^{-1}\), obtaining \(v'\).
Then \(v'(x,y)\) commutes with \((1+y)^c=1+cy\), so
\([v',b^c]\) is the required nonempty reduced word.
\end{proof}

Applying Proposition~\ref{un:poly} to \(P^m\), for \(m\ge1\),
gives the same root test for \(P(Z)^m=0\). Indeed, evaluation
at \(Z\) preserves products in \(\Z[T]\), and \(P^m\) and \(P\)
have the same complex zeros. The law may depend on \(m\).

\subsection{A single matrix test and optimal growth for powers}

The root criterion decides existence once the individual relation
parameters are known. Testing a \emph{given} word requires only
polynomial division, with no decision procedure for complex freeness.

\begin{proposition}[One test pair]\label{un:four}
Let \(P\in\Z[T]\setminus\{0\}\).
A word \(w\) is a law for all square-zero pairs with \(P(Z)=0\)
if and only if \(P\) divides each of the four coefficients
\(l,u,d,e\) of \eqref{un:form} in \(\Z[T]\).
Equivalently, it suffices to test \(w\) on one pair of matrices of
order four over \(\Z[T]/(P)\).
\end{proposition}
\begin{proof}
Write \(t\) for the image of \(T\) in this quotient.
On the free module with basis \(b_0,b_1,b_2,b_3\), specify the
endomorphisms \(x,y\) by listing their values on the basis in order,
\[
   x=(b_1,0,b_3,0),\qquad
   y=(b_2,t b_0-b_3,0,t b_2).
\]
Then \(x^2=y^2=0\) and \(xy+yx=tI\). Applying the difference
\(w(x,y)-1\) to \(b_0\) gives
\(t e(t)b_0+l(t)b_1+u(t)b_2+(d(t)-e(t))b_3\).
Thus \(P\) divides \(Te,l,u,d-e\).
The determinant of the standard matrix in \eqref{un:form} is one,
so cancellation of \(T\) in \(\Z[T]\) gives
\[
                    d+e+Tde=lu.
\]
It follows that \(P\) divides \(2e\). The polynomials \(2\) and
\(T\) have no common irreducible factor in \(\Z[T]\), so divisibility
of both \(2e\) and \(Te\) gives \(P\mid e\), including multiplicities.
This also gives \(P\mid d\). The converse follows from
\eqref{un:form} over any ring.
\end{proof}

\begin{theorem}[Length of a universal law]\label{un:growth}
Suppose \(P\) satisfies Proposition~\ref{un:poly} and \(P\ne\pm1\).
Let \(L_P(m)\) be the shortest positive length of a reduced law
under \(P(Z)^m=0\), for \(m\ge1\). Then \(L_P(m)=\Theta_P(m)\).
If \(D=\deg P>0\), every such word has at least \(4mD+2\)
syllables, including when \(P(0)=0\).
If \(P\) is an integer of absolute value greater than one, the
minimum syllable count is one for every \(m\).
\end{theorem}

\begin{proof}
Choose a law \(v\) for \(P\), and frame it beginning with \(a\) as in
Lemma~\ref{sim:frame}. It remains a law under conjugation.
By Proposition~\ref{un:four} the lower left entry of its matrix
is a multiple of \(TP\) over \(\Z[T]\). Apply
\eqref{sim:square} and the final commutator of Theorem~\ref{sim:linear}
over this ring at the least dyadic order \(2^j\ge m\).
This gives a nonempty reduced word \(w\) of length at most
\(8(|v|+5)m\), measuring \(v\) before framing,
with \(M_w-I\) divisible entrywise by \((TP)^m\).
Dividing the three entries that contain a factor \(T\) by that
factor still leaves \(P^m\) in each. Proposition~\ref{un:four}
gives the universal law.

For \(D>0\) the cyclically combined word cannot be a power of a
single generator. Indeed a nonzero exponent would be a nonzero
integer coefficient in \eqref{un:form}, which \(P^m\) cannot divide.
Conjugation preserves the law in either direction.
By Proposition~\ref{un:four} all four coefficients of the original
word are divisible by \(P^m\). Thus
\[
       \operatorname{tr}M_w-2=T(d+e)=T(lu-Tde)
                            \quad\text{is divisible by }TP^{2m}.
\]
The trace is unchanged under cyclic combination and the degree
of its difference from two is half the cyclic syllable count.
This proves the bound even if \(T\) is a factor of \(P\).

For \(P=\pm c\), \(c\ge2\) an integer, \(a^{c^m}\) is a law.
A cyclically combined pure power must have exponent divisible by
\(c^m\), by Proposition~\ref{un:four}. In the remaining case the
leading coefficient of \(\operatorname{tr} M_w-2\) is a nonzero
multiple of \(c^{2m}\) in \(\Z\). Its absolute value is the product
of the absolute exponents after cyclic combination, at most
\(2^{|w|}\). This gives the linear lower bound also in this case.
If \(P=\pm1\) only the zero ring satisfies the constraint and length
one always suffices.
\end{proof}

There is also a lower bound sensitive to the size of \(P\).
For \(t=\pm4\) every such word satisfies
\[
                         2|P(t)|^m+1\le3^{|w|}.
\]
Indeed the four quantities \(2|l(t)|+1,2|u(t)|+1,4|d(t)|+1,4|e(t)|+1\)
start at one. By the two recurrences following \eqref{un:form},
the maximum grows by at most a factor of three per letter.
At least one coefficient is nonzero at \(t\), since the two shears
are free there. Each is a multiple of \(P(t)^m\).
For a constant \(P\) of modulus at least two this implies
\(m<2|w|\), the bound used in the formal length statement.

For \(P=T\) and \(m=1\) the six-syllable bound is attained.
For instance \(a b^{-2} a b a^{-2} b\) has vanishing constant
terms in all four coefficients. Its eight letters are also optimal.
Indeed the sums of the exponents of \(a\) and of \(b\) must each
vanish, so the letter count is even. In a six-syllable word of
length six each generator occurs three times, which is impossible.
\section{Explicit bounds for the length of a relation}
\label{qt:section}
\begingroup
\newcommand{\qtred}{\operatorname{red}}
\newcommand{\qtceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\qtfloor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\qtnorm}[1]{\left\lVert #1\right\rVert_1}

Throughout this section \(\log\) means \(\log_2\), and \(\ln\) is the natural
logarithm. Write \(q=\pm s/t\) in lowest terms, with \(s,t\) positive
integers and \(s<4t\). We use the generators
\[
  a\longmapsto A(q)=\begin{pmatrix}1&0\\q&1\end{pmatrix},
  \qquad b\longmapsto B=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Interchanging the coordinates makes the first generator upper triangular
and the second lower triangular. Denote the matrix of a word \(w\) by
\([w]\). We count letters in the alphabet \(a^{\pm1},b^{\pm1}\) after free
reduction and write \(|w|\) for this length. A syllable is a maximal
nonzero power of one generator in the reduced word. Write \(\sigma(w)\)
for the number of syllables. Let \(L(s,t)\) and \(S(s,t)\) be the minima
of these two quantities over nonempty reduced words with value \(I_2\),
with the convention that the minimum of the empty set is \(+\infty\).
Replacing \(a\) by \(a^{-1}\) handles the sign of \(q\) and preserves
both lengths. We take \(q=s/t\) in the counting argument.

\subsection{The dependence on the prime factors of the denominator}

For each prime power \(p^e\parallel t\), put
\[
 \delta_p=1-p^{-1},\qquad A_{p,e}=(e+1)\delta_p,\qquad
 \lambda_{p,e}=\frac{A_{p,e}+\sqrt{A_{p,e}^2+4/p}}{2}.
\]
Set
\[
 \Delta(t)=\prod_{p^e\parallel t}\lambda_{p,e},\qquad
 \tau_0(t)=\prod_{p^e\parallel t}(e+1),\qquad X=\frac{\sqrt{s}}{\Delta(t)}.
\]
Empty products are one.

\begin{theorem}[Uniform estimates]\label{qt:uniform}
For every fixed rational \(y\) with \(1/2\le y<1\), put
\[
 c(y)=\frac{\log(1/(1-y))+\ln 2}{2y}.
\]
Uniformly in the reduced numerators \(1\le s<4t\), as \(t\to\infty\),
\begin{align}
  \log L(s,t)&\le \bigl(c(y)+o(1)\bigr)X+O_y(\log(2t)),\label{qt:length}\\
  \log S(s,t)&\le \bigl((\ln 2)/2+o(1)\bigr)X+O(\log(2t)).\label{qt:syllables}
\end{align}
In particular, taking \(y=4/7\) gives
\[
 c_*=\frac78\left(\log\frac73+\ln 2\right)
     =1.67609715\ldots,\qquad
 L(s,t)\le 2^{(c_*+o(1))\sqrt t}.
\]
Also \(S(s,t)\le 2^{((\ln 2)/2+o(1))\sqrt t}\).
The two asymptotic bounds may use different relations.
\end{theorem}

The proof gives finite cutoffs for both lengths of a single word in
Theorem~\ref{qt:finite}. For instance, \eqref{qt:length} gives a uniform
polynomial bound on the letter length whenever
\(s\le\Delta(t)^2(\log(2t))^2\). For a fixed prime \(p\) and \(t=p^e\),
it gives \(\log L(s,t)=O_p(\sqrt{s}/\log t+\log t)\).

The counting argument will track the logarithm of the size of a set of
small matrices and the exponent needed to clear their denominators.
A first family of suffixes buys many new words for a small increase in
the latter exponent. A second family increases the count without
increasing the denominator of the suffix matrix. Its members can have
nonintegral intermediate products. We first count the returns to
integer matrices that make this second family possible.

\subsection{An exact local return count}

Fix an integer \(M\ge2\). Choose \(j_1,i_1,\ldots,j_M,i_M\) independently
and uniformly modulo \(t^M\), and form
\[
 U=B^{j_1}A(q)^{i_1}\cdots B^{j_M}A(q)^{i_M}.
\]
Let \(P_M(t)\) be the probability that \(U\) is integral, and put
\(D_M(t)=t^M P_M(t)\). The identity
\begin{equation}\label{qt:F}
 F(x)=\begin{pmatrix}x&t\\1&0\end{pmatrix},\qquad
 F(j)F(si)=tB^j A(q)^i
\end{equation}
shows that the event is well defined on the stated residues. It means
that every entry of the product of the \(2M\) matrices \(F\) vanishes
modulo \(t^M\). Since \(s\) is a unit modulo \(t^M\), all the variables
\(x=j\) and \(x=si\) are independent and uniform there. In particular
the probability depends only on \(t\) and \(M\).

For the next lemma fix \(p^e\parallel t\) and abbreviate \(f=\delta_p\).
Start with \(W_0(0)=1\) and all other entries zero. In order of
increasing \(j\), add the following contributions from each state
\((j,h)\), omitting destinations with first coordinate larger than \(2M\).
\begin{equation}\label{qt:transition}
\begin{aligned}
 W_j(h)\begin{cases}1&r=h,\\ f&r<h\end{cases}
 &\ \longrightarrow\ W_{j+1}(h+e-2r),
 &&0\le r\le\min(e,h),\\
 W_j(h)/p&\ \longrightarrow\ W_{j+2}(h),
 &&h>e.
\end{aligned}
\end{equation}
We write \(W^{(p,e)}\) when several primes are involved.

\begin{lemma}\label{qt:local}
The recursion gives
\begin{equation}\label{qt:gain}
 D_M(t)=\prod_{p^e\parallel t} W^{(p,e)}_{2M}(0)\ge1 .
\end{equation}
For each prescribed path contributing to a local return, the allowed
next values of \(x\), conditional on any compatible actual prefix,
form a union of residue classes modulo \(p^{e+1}\). Its proportion
depends only on the prescribed transition. For a transition of length
two the entire restriction is imposed at the first position.
\end{lemma}

\begin{proof}
Use \(v_p\) for the \(p\)-adic valuation. A column is primitive at \(p\)
if at least one entry is a unit at \(p\). Starting at the identity,
multiply on the right by the successive \(F(x)\). After each step divide
by the largest common power of \(p\) in the entries. Write \(G=[c,d]\)
for the resulting matrix with columns \(c,d\), and put
\(h=v_p(\det G)\). The height \(h\) is nonnegative. A step dividing
by \(p^r\) changes it by \(e-2r\). Thus at time \(2M\) height zero
means that the total exponent removed is \(Me\). This is equivalent
to local integrality of \(U\) by \eqref{qt:F}, since a larger total
exponent would force negative height.

At an instant when \(c\) is primitive, let \(m\) be the lesser of the
valuations of the two components of \(xc+d\). We have
\[
 GF(x)=[xc+d,tc],\qquad \det[c,xc+d]=\det G.
\]
In particular \(m\le h\). For \(0\le r\le h\), the condition \(m\ge r\)
is a single residue class of \(x\) modulo \(p^r\). A unit component of
\(c\) determines this class, and the other congruence follows from
\(p^r\mid\det G\).

If \(m=r\le\min(e,h)\), we divide by \(p^r\) and retain a primitive
first column. The conditional probability is \(p^{-r}\) for \(r=h\)
and \(p^{-r}f\) for \(r<h\). For the remaining event \(m>e\) one
necessarily has \(h>e\), and the conditional probability is \(p^{-e-1}\).
Division by \(p^e\) now gives a first column divisible by \(p\) and a
primitive second column. The next multiplication restores a primitive
first column for every value of the next variable and involves no
division. These two positions together return to height \(h\).
If only one position remains, the first of these two steps ends at
height \(h-e>0\) and cannot give a return.

The transitions exhaust disjoint events. Each uses only the new
variable modulo \(p^{e+1}\) once the current matrix is known, and
\(eM\ge e+1\). Factoring \(p^{-r}\) from each probability, with \(r\)
the total exponent removed in that transition, leaves exactly the
weights in \eqref{qt:transition}. Every successful path removes \(Me\)
powers of \(p\), so the local probability is \(p^{-Me}W_{2M}(0)\).
The Chinese remainder theorem gives \eqref{qt:gain}. Repeating the
two steps \(0\to e\to0\) gives weight one for every prime.
\end{proof}

For example, \(W_4(0)=1+ef^2\). The second step from height \(e\)
uses one of \(r=0,\ldots,e\), after which the next two steps must
return via height \(e\). The choice \(r=e\) has total weight \(1\),
and each of the other \(e\) choices has weight \(f^2\).

\begin{lemma}[Growth of the local count]\label{qt:growth}
Let \(\lambda=\lambda_{p,e}\). Then \(W_{2M}(0)\le\lambda^{2M}\).
For \(M\ge3\), put \(n=2M-4\). We also have
\begin{equation}\label{qt:lowergain}
 W_{2M}(0)\ge \frac{f^2\lambda^n}{2n(ne+1)}.
\end{equation}
\end{lemma}

\begin{proof}
Evaluation of \(x^2-(e+1)fx-1/p\) at \(1,(e+1)f,e+1\) gives
\[
 1<\lambda,\qquad (e+1)f<\lambda<e+1 .
\]
For the upper bound put \(\psi(0)=1/\lambda\) and \(\psi(h)=1\)
for \(h\ge1\). Multiply every transition weight from \(h\) to
\(h'\) of length \(a\) by \(\lambda^{-a}\psi(h')\). The sum of
the resulting weights is at most \(\psi(h)\). At \(h=0\) the sum is
\(1/\lambda\). For \(1\le h<e\) it is at most
\((hf+1)/\lambda\le(e+1)f/\lambda\), since \(2f\ge1\).
At \(h=e\) it is \((ef+1/\lambda)/\lambda\le1\), because
\(\lambda-ef-1/\lambda=f(1-1/\lambda)\). For \(h>e\) it equals
\((e+1)f/\lambda+1/(p\lambda^2)=1\). Iterate on the finite tree
of paths and retain only leaves of length \(2M\) ending at zero.
The factors \(\psi(0)\) at the root and leaves cancel.

For the lower bound, use \(r=0\) twice at the start and \(r=e\)
twice at the end. These four steps have combined weight \(f^2\).
The middle part starts and ends at \(2e\) and we require it to stay
at least \(2e\) high at the endpoints of its transitions. In this
region all increments \(e-2r\), \(0\le r\le e\), are available
with length one and weight \(f\), as is the zero increment of length
two and weight \(1/p\).

Put \(k=n/2\). Let \(a_j\) be the total weight of all unrestricted
walks of duration \(j\) with these increments. With \(A=(e+1)f\),
\[
 a_0=1,\qquad a_1=A,\qquad
 a_j=Aa_{j-1}+p^{-1}a_{j-2}\quad(j\ge2).
\]
We have \(A\ge1\) and \(\lambda\le7A/5\), since
\((7A/5)^2-A(7A/5)=14A^2/25>1/p\).
The recurrence gives \(a_j\ge(5/7)\lambda^j\) by induction.

Write \(b_d\) for the weight of walks of duration \(k\) with
displacement \(d\). Pair any two with the same displacement and
negate the increments of the second by sending \(r\) to \(e-r\)
and keeping the length-two steps fixed. Concatenation gives a
zero-displacement walk with the product weight. The map is injective
since the cut at time \(k\) is a transition boundary. As
\(-ke\le d\le ke\), Cauchy--Schwarz gives total return weight at least
\[
 \sum_d b_d^2\ \ge\ \frac{a_k^2}{ne+1}
 \ \ge\ \frac{\lambda^n}{2(ne+1)} .
\]

Rotate each such sequence after a minimum of its partial sums, keeping
each length-two transition intact. All resulting partial sums are
nonnegative. Rotation preserves weight and each output has at most
\(n\) preimages. Appending the four fixed steps proves
\eqref{qt:lowergain}.
\end{proof}

\subsection{Finite parameters and search bounds}

Fix \(M\ge2\) and a rational \(1/2\le y<1\). All definitions below
apply also when \(t=1\). Define the positive integer
\[
 b_*=\min\{b\ge1:\ b\text{ is an integer and }b^{2M}D_M(t)\ge s^M\}.
\]
Write
\begin{align*}
 u&=\qtceil{\log(t+1)},\qquad v=\qtceil{\log s},\qquad
 h=\qtceil{80\sqrt{\frac{t}{4t-s}}},\\
 g&=\max\left\{\qtceil{u/2},\ u-2\qtceil{\log((1+v)\tau_0(t))}\right\},\\
 R_0&=4\max\left\{\qtceil{(s^2/t)^{1/4}},\ \qtceil{b_* /(1+v)}\right\},
 \qquad V_0=2R_0+u,\qquad E=8V_0,\\
 z&=\qtceil{\frac{b_*+4u+6}{y}},\qquad
 R=\max\left\{R_0,\ \qtceil{\frac z2\log\frac{1}{1-y}}\right\},
 \qquad \beta=\frac2z,\\
 C&=M(2R+2),\qquad V=C+u,\qquad B_0=(t+1)2^R,\\
 r&=2^{23}V^2,\qquad n_0=4hr,\qquad \eta=M+1 .
\end{align*}
The two phases will have \(I\) and \(J\) rounds, respectively. Put
\begin{align*}
 \alpha&=\frac{z}{z-2},\qquad \tau=\frac{2u+1}{g}+\frac1u,\\
 I&=\min\{i\ge0:\ (1+g/E)^i\ge128u^2(h+1)\},\\
 J&=\min\{j\ge0:\ \alpha^j\ge\tau\},\qquad N=I+J ,
\end{align*}
where the minima are over integers. For \(0\le i\le N\) let
\begin{equation}\label{qt:cutoffs}
\begin{aligned}
 \chi_i&=3^{\min(i,I)}2^{\max(i-I,0)},\\
 d_i&=\chi_i\bigl(n_0+4iu(n_0+2\eta)B_0\bigr),\\
 f_i&=\chi_i\bigl(n_0+8iu(n_0+2\eta)\bigr).
\end{aligned}
\end{equation}

\begin{theorem}[Finite bounds]\label{qt:finite}
There is a nonempty freely reduced word \(w\) such that
\begin{equation}\label{qt:certificate}
 [w]=I_2,\qquad |w|\le2d_N,\qquad \sigma(w)\le2f_N.
\end{equation}
\end{theorem}

All the cutoffs can be computed by rational or integer arithmetic.
In particular \(R\) is the least integer at least \(R_0\) satisfying
\(4^R\ge(1-y)^{-z}\), and the two round counts use comparisons of
rational powers. In \eqref{qt:transition} the weights at time \(j\)
can be scaled by \(p^j\), giving integer multipliers \(p\) or \(p-1\)
for a one-position transition and \(p\) for a two-position transition.
States with height greater than \(e(2M-j)\) cannot return by time \(2M\).

\begin{remark}[Examples]\label{qt:examples}
For \(s=399999999\), \(t=100000000=2^8 5^8\), \(M=64\), and
\(y=4/7\), the recursion and the preceding integer comparisons give
\[
 \begin{aligned}
 (u,v,b_*,g,R_0,z,R)&=(27,29,710,14,800,1442,882),\\
 (V,h,I,J)&=(113051,800000,23289,993),\\
 \bigl(\qtceil{\log(2d_N)},\qtceil{\log(2f_N)}\bigr)&=(38915,38007).
 \end{aligned}
\]
For \(s=997,\ t=10^9\) with the same \(M,y\), the last pair is
\((907,741)\). These bound the binary logarithms of the letter and
syllable counts of a witness.
Neither example computes the shortest relation.
\end{remark}

\subsection{Denominators, real boxes and the starting family}

For a real two-by-two matrix set
\[
 H(X)=2\max_{i,j}|X_{ij}|,\qquad \qtnorm{X}=\max_j\sum_i|X_{ij}|.
\]
Then \(H(XY)\le H(X)\qtnorm{Y}\) and \(\qtnorm{XY}\le
\qtnorm{X}\qtnorm{Y}\).

We use a cost \(\nu\) on the free group. In a factorization of a word,
charge one for a nonzero power \(a^i\) if \(t\nmid i\), and zero if
\(t\mid i\). Every power \(b^j\) costs zero. In addition, any nonempty
reduced word of at most \(2M\) syllables with integral matrix can be
used as a single factor of cost zero. Allow cancellations between
factors. Define \(\nu(w)\) to be the minimum total cost of a
factorization of \(w\), with the empty factorization allowed for the
identity. A factorization into syllables always exists and the costs
are nonnegative integers.

\begin{lemma}\label{qt:cost}
The cost is subadditive, invariant under inversion and at most \(|w|\).
The matrix \(t^{\nu(w)}[w]\) is integral. For every cut \(w=xy\)
of a reduced word at a letter boundary,
\begin{equation}\label{qt:cut}
 \nu(x)+\nu(y)\le\nu(w)+\eta .
\end{equation}
\end{lemma}

\begin{proof}
The first assertions follow by concatenating and inverting
factorizations, using \(A(q)^i=A(iq)\) and integrality of the inverse
of an integral determinant-one matrix. To prove \eqref{qt:cut},
expand an optimal factorization letter by letter as a walk in the
Cayley tree. The walk must visit \(x\), which lies on the geodesic
from the identity to \(w\). Cut at one such visit. At most one
factor is split. A single power splits into at most two powers. A
factor of at most \(2M\) syllables has at most \(M\) syllables of type
\(a\), and after the cut the two pieces together have at most \(M+1\).
Refactor the pieces into single powers to obtain the assertion.
\end{proof}

Both the letter length and the syllable count are subadditive under
free multiplication. In the latter case, whole syllables can cancel
at the join, after which at most one pair of syllables merges.

\begin{lemma}[Real boxes]\label{qt:boxes}
For an integer \(w\ge1\), matrices of determinant one and height at
most \(2^w\) can be divided into at most
\[
 Z(w)=w\,2^{2w+3}
\]
classes such that \(H(Y^{-1}X)\le10\) in each class. A second
partition with the same bound on the number of classes gives
\(H(XY^{-1})\le10\).
\end{lemma}

\begin{proof}
Choose a largest entry in absolute value, say \(x=|X_{ij}|\), using a
fixed tie rule. Since \(1\le2x^2\) and \(x\le2^{w-1}\), one can choose
\(D=2^a\), \(0\le a\le w-1\), with \(x\le D\le2x\).
Let \(i'\) denote the other row and put \(\theta_X=X_{i'j}/X_{ij}\).
Record \(i,j,a\) and the interval containing \(\theta_X\) in a
partition of \([-1,1]\) into \(2^{2w+1}\) equal intervals, assigning
each endpoint to just one interval. This gives at most \(Z(w)\) labels.
The determinant identity yields
\(\left|X_{i'k}-\theta_X X_{ik}\right|\le 2/D\) for each column \(k\).
A pair with the same label therefore satisfies
\[
 |Y_{il}X_{i'k}-Y_{i'l}X_{ik}|
 \le 2+2+D^2 2^{-2w}\le5
\]
for all \(k,l\). Up to signs these are the entries of \(Y^{-1}X\).
Applying this construction to transposes gives the second partition.
\end{proof}

\begin{lemma}[Starting family]\label{qt:start}
There are at least \(2^{7r/16}\) distinct reduced words with height at
most \(10\) and letter length, syllable count and cost all at most \(n_0\).
\end{lemma}

\begin{proof}
Set \(\theta=\arccos(1-q/2)\in(0,\pi)\).
Conjugation \(X\mapsto D^{-1}XD\) with \(D=\operatorname{diag}(1/\sqrt q,1)\)
takes \(A(q)B^{-1}\) and \(B^{-1}A(q)\), respectively, to
\[
 P=\begin{pmatrix}1&-\sqrt q\\ \sqrt q&1-q\end{pmatrix},
 \qquad Q=\begin{pmatrix}1-q&-\sqrt q\\ \sqrt q&1\end{pmatrix}.
\]
For each of \(X=P,Q\) the characteristic polynomial gives
\[
 \begin{aligned}
 X^m&=\cos(m\theta)I_2+
 \frac{\sin(m\theta)}{\sin\theta}(X-\cos\theta I_2),\\
 \frac{\qtnorm{X-\cos\theta I_2}}{\sin\theta}
 &=\frac{1+\sqrt q/2}{\sqrt{1-q/4}}\le\frac4{\sqrt{4-q}} .
 \end{aligned}
\]
Place \(0,\theta,\ldots,h\theta\) modulo \(\pi\) into \(h\) equal
intervals. Two in the same interval yield \(1\le m\le h\) with
\(|\sin(m\theta)|\le\pi/h\). Both \(m\)-th powers then have column
norm at most \(1+\pi/20<7/6<2^{1/4}\).

Use \(r\) blocks, each either \((ab^{-1})^m\) or \((b^{-1}a)^m\).
All \(2^r\) words are reduced
and distinct, since the blocks have equal letter length and distinct
initial letters. Returning to the original coordinates increases the
largest absolute entry by a factor at most
\(\max(1,\sqrt q,1/\sqrt q)\le2\sqrt t\). Thus every height is at most
\(2^{w_0}\), where \(w_0=\qtceil{r/4+u/2+2}\).

Take a largest class from Lemma~\ref{qt:boxes}, fix \(v_0\) in it,
and replace each \(v\) in the class by \(\qtred(v_0^{-1}v)\).
Left translation in the free group preserves distinctness. The new
words have height at most \(10\) and length at most \(4hr=n_0\).
Their logarithmic count is at least
\[
 r-\log Z(w_0)\ge r/2-u-9-\log r\ge7r/16 .
\]
Here \(V\ge9\) and \(r=2^{23}V^2\) imply \(r\ge2560\),
\(u\le r/512\), \(\log r\le r/32\), and \(w_0\le r\).
\end{proof}

\subsection{Two families of suffixes}

A pair of syllables in this construction has one power of \(a\)
and one power of \(b\), both nonzero. Within a given family we use
a single order for all pairs. We will always choose the order so
that the first syllable of a suffix has different generator type
from the last syllable of the original word. In particular no
syllables merge at this boundary.

\begin{lemma}[First phase]\label{qt:firstsuffix}
For either order and any integer \(\ell\ge1\), there is a family
\(\mathcal A_\ell\) of suffixes with exactly \(\ell\) pairs, each
pair of length at most \(B_0\) and cost at most one. For some integer
\(D\le2R_0\ell\) we have
\begin{equation}\label{qt:firstgain}
 \qtnorm{[v]}\le 2^{D+2\ell}\quad(v\in\mathcal A_\ell),\qquad
 \log|\mathcal A_\ell|
 \ge D+2\ell+g\ell-\log(2R_0\ell).
\end{equation}
\end{lemma}

\begin{proof}
Let \(m=\max(1,\lfloor t/s\rfloor)\). At levels \(A',B'\) between
\(1\) and \(R_0\), use powers \(a^i,b^j\) with
\[
 m2^{A'-1}\le |i|<m2^{A'},\qquad
 2^{B'-1}\le |j|<2^{B'} .
\]
Both signs are available, giving \(m2^{A'+B'}\) pairs. We have
\(m\le t\) and \(R_0\le R\), which gives the length bound.
For \(q\le1\) we have \(qm\le1\), and for \(q>1\) we have \(m=1\)
and \(q<4\). Hence \(1+q|i|\le4\cdot 2^{A'}\) and
\(1+|j|\le2^{B'}\). Their product bounds the column norm of the pair.

Choose a most frequent sum \(D\) of the \(2\ell\) levels. At least
\(R_0^{2\ell}/(2R_0\ell)\) level sequences attain this sum.
The exponents uniquely determine the levels, and all pairs are read
uniquely from the syllables. The logarithmic count is therefore at
least \(D+\ell\log(mR_0^2)-\log(2R_0\ell)\).
By Lemmas~\ref{qt:local} and~\ref{qt:growth},
\[
 D_M(t)^{1/(2M)}\le\Delta(t)\le\tau_0(t),\qquad
 b_*\ge\sqrt{s}/\tau_0(t).
\]
The two choices in the maximum defining \(R_0\), together with
\(m\ge t/(2s)\), now give
\[
 mR_0^2\ge
 \max\left\{8\sqrt t,\ \frac{8t}{((1+v)\tau_0(t))^2}\right\}.
\]
As \(u=1+\lfloor\log t\rfloor\), the first bound gives
\(\log(mR_0^2)-2\ge1+\tfrac12\log t\ge\lceil u/2\rceil\).
The second gives the other term defining \(g\). This proves
\eqref{qt:firstgain}.
\end{proof}

For the second phase we use blocks of \(M\) pairs whose entire
matrix is integral. To bound their weights uniformly in the residue
classes, put \(T_0=t^2\). At a position of type \(a\) take
\(\rho=q\), and at one of type \(b\) take \(\rho=1\). Use
\begin{equation}\label{qt:range}
 m_\rho=\lceil1/\rho\rceil,\qquad
 m_\rho\le |i|\le m_\rho 2^R-1,\qquad c_\rho(i)=1+\rho|i|.
\end{equation}
The weight parameter \(c(v)\) of a block is the product of the
\(2M\) factors \(c_\rho(i)\). It bounds \(\qtnorm{[v]}\).
Each pair has length at most \(B_0\) since \(m_q\le t\).
Also \(2\le c_\rho(i)\), \(c_1(i)\le2^R\) and \(c_q(i)\le4\cdot2^R\).
The last inequality follows from \(m_q=1\) for \(q\ge1\), and from
\(qm_q<1+q\) for \(q<1\). Thus
\begin{equation}\label{qt:blockcost}
 4^M\le c(v)\le 2^C .
\end{equation}

\begin{lemma}[Weight of integral blocks]\label{qt:blockmass}
For either order, let \(\mathcal B\) consist of all the blocks from
\eqref{qt:range} whose matrices are integral. Then
\begin{equation}\label{qt:mass}
 \sum_{v\in\mathcal B}c(v)^{-1-\beta}\ge1 .
\end{equation}
\end{lemma}

\begin{proof}
First take the order used in \eqref{qt:F}. Each residue class \(d\)
modulo \(T_0\) satisfies
\begin{equation}\label{qt:residue}
 \sum_{\substack{m_\rho\le |i|<m_\rho2^R\\i\equiv d\bmod T_0}}
 c_\rho(i)^{-1-\beta}
 \ \ge\ \frac{Q}{\rho T_0},\qquad
 Q=z\bigl((2+4T_0)^{-\beta}-2^{-\beta R}\bigr).
\end{equation}
Indeed, for each sign the first admissible absolute value is at most
\(m_\rho+T_0-1\). Its corresponding \(c_\rho\) is at most \(2+4T_0\)
since \(\rho(m_\rho-1)<1\). The next point after the final admissible
absolute value has \(c_\rho\) at least \(1+\rho m_\rho 2^R\ge2^R\).
The range is nonempty for each class and sign, as
\(R\ge z/2\ge2u+3\) implies \(2^R\ge2+4T_0\).
The spacing in \(c_\rho\) is \(\rho T_0\). Comparing each sum with
the integral of \(x^{-1-\beta}\) from \(2+4T_0\) to \(2^R\) gives
\eqref{qt:residue}, using \(2/\beta=z\).

Fix one successful path for each prime \(p\mid t\) in
Lemma~\ref{qt:local}. Given any compatible prefix of actual integer
exponents, the allowed next exponents at \(p\) form a proportion
\(\pi_{p,j}\) of classes modulo \(p^{e+1}\) at position \(j\).
Multiplication by \(s\) at the \(a\)-positions preserves this
proportion. For the second position of a length-two transition the
proportion is one. The classes can vary with the prefix, but the
proportion depends only on the prescribed path. As each
\(p^{e+1}\) divides \(T_0\), the Chinese remainder theorem gives
exactly \(T_0\prod_{p\mid t}\pi_{p,j}\) allowed classes modulo \(T_0\).
By \eqref{qt:residue}, after every compatible prefix the sum of
the next weights is at least \((Q/\rho_j)\prod_{p\mid t}\pi_{p,j}\).

Inducting backwards from the last position multiplies these bounds.
Different tuples of local paths are disjoint, so summing over the
tuples and applying \eqref{qt:gain} gives
\[
 \sum_{v\in\mathcal B}c(v)^{-1-\beta}
 \ge P_M(t)(Q^2/q)^M=D_M(t)(Q^2/s)^M .
\]
For \(t=1\) the same formula follows directly from
\eqref{qt:residue}. Finally \(e^{-x}\ge1-x\) for \(x\ge0\) gives
\[
 Q\ge z(1-2^{-2R/z})-2\ln(2+4t^2)
    \ge zy-2\ln(2+4t^2)\ge b_* ,
\]
since \(\ln(2+4t^2)\le\ln6+2\ln t\le3+2u\).
The defining inequality for \(b_*\) proves \eqref{qt:mass}.

For the other order reverse each word. With \(P\) the matrix
exchanging the two coordinates, \(X\mapsto PX^TP\) reverses products
and fixes both generators. This preserves integrality, and the
product of the factors \(c_\rho(i)\) is unchanged.
\end{proof}

\begin{lemma}[Second phase]\label{qt:secondsuffix}
For either order and every integer \(W\ge1\) there is a family
\(\mathcal D_W\) of cost-zero suffixes with integral matrices such that
\begin{equation}\label{qt:secondgain}
 \log|\mathcal D_W|\ge(1+\beta)W,\qquad
 \qtnorm{[v]}\le2^{W+C}\quad(v\in\mathcal D_W).
\end{equation}
Each suffix has fewer than \(W/2+M\) pairs and can be recovered from
the right end of a longer word whenever no syllables merge at the join.
\end{lemma}

\begin{proof}
Starting at the right end, prepend blocks from \(\mathcal B\) until
the product of their parameters \(c\) first reaches \(2^W\).
By \eqref{qt:blockcost} the tree is finite and each leaf product is
less than \(2^{W+C}\). Before the final block there are fewer than
\(W/2\) pairs because each pair contributes at least four.
Every block is an allowed zero-cost factor. Each leaf is read uniquely
in groups of \(2M\) syllables from the right, stopping at the first
crossing of the threshold. The inverse word can be decoded from the
left in the same way. Assign weight one at the root and multiply by
\(c(v)^{-1-\beta}\) on adding \(v\). Lemma~\ref{qt:blockmass} gives
total leaf weight at least one. Each leaf has weight at most
\(2^{-(1+\beta)W}\), proving the count. Submultiplicativity gives
the norm bound.
\end{proof}

\subsection{Converting prefix multiplicity into another count}

Suppose, for a contradiction, that \eqref{qt:certificate} has no
nonempty reduced solution. For \(0\le i\le N\) and integers \(n\ge0\)
let \(\mathcal F_i(n)\) consist of all reduced words \(v\), including
the empty word, satisfying
\[
 |v|\le d_i,\quad \sigma(v)\le f_i,\quad H([v])\le10,\quad \nu(v)\le n .
\]
Set \(k_i(n)=\log|\mathcal F_i(n)|\).
The matrix map is injective on every such set. Otherwise the reduced
quotient of two distinct words with the same value would give
\eqref{qt:certificate}, by subadditivity and monotonicity of the
cutoffs.

\begin{lemma}[Two upper bounds]\label{qt:grid}
For all \(i,n\) in these ranges,
\begin{align}
 k_i(n)&\le4u(n+4),\label{qt:rough}\\
 k_i(n)&\le(2u+1)n+11+\log(1+u).\label{qt:sharp}
\end{align}
\end{lemma}

\begin{proof}
Put \(T=t^n\). By Lemma~\ref{qt:cost}, scaling the matrices by \(T\)
gives integral entries in \([-5T,5T]\). This gives
\(k_i(n)\le4\log(10T+1)\), proving \eqref{qt:rough}.
For \eqref{qt:sharp}, the determinant after scaling is \(T^2\).
The first column is nonzero and can be written uniquely as
\(c(x,y)^T\) with \(c\ge1\) an integer and \((x,y)\) a primitive
integer vector. For \(l=\max(|x|,|y|)\) there are at most \(8l\)
directions, and \(c\le5T/l\). Given this column, the difference of
any two possible second columns is an integral multiple of \((x,y)^T\).
Thus at most \(1+10T/l\) choices remain. The number of matrices is
bounded by
\[
 \begin{aligned}
 \sum_{l=1}^{5T}8l\,\frac{5T}{l}\left(1+\frac{10T}{l}\right)
 &\le 200T^2+400T^2(1+\ln(5T))\\
 &\le 2^{11}T^2(1+\log T).
 \end{aligned}
\]
Taking logarithms and using
\(\log(1+un)\le\log(1+u)+\log(1+n)\le\log(1+u)+n\)
gives the result.
\end{proof}

\begin{lemma}[Branching]\label{qt:branch}
Fix \(i<N\) and \(n\ge0\) satisfying \(n+2\eta\le\chi_i(n_0+2\eta)\).
Put \(k=k_i(n)\) and \(E_i=4V+50+5\log d_i\).
There are nonnegative integers \(n_1,n_2\) with
\[
 n_j+2\eta\le\chi_{i+1}(n_0+2\eta)\quad(j=1,2)
\]
such that, writing \(n'=(n_1+n_2)/2\) and
\(k'=(k_{i+1}(n_1)+k_{i+1}(n_2))/2\), one has
\begin{equation}\label{qt:branchbounds}
 \begin{array}{lll}
 i<I     & k'\ge(1+g/E)k-E_i, & n'\le n+\eta+k/E,\\
 i\ge I  & k'\ge\alpha k-E_i, & n'\le n+\eta .
 \end{array}
\end{equation}
\end{lemma}

\begin{proof}
If \(k=0\) take \(n_1=n_2=n\). Otherwise put \(d=d_i\) and partition
the nonempty words by letter length and type of their last generator,
ignoring its sign. Take a largest class \(\mathcal U\). Its words have
the same length \(d'\) with \(1\le d'\le d\), and \(K=\log|\mathcal U|\)
satisfies
\begin{equation}\label{qt:class}
 K\ge k-2-\log d,\qquad \log(K+1)\le 2+\log d .
\end{equation}
Indeed at least half the words are nonempty, there are at most \(2d\)
classes, and \(\sum_{j=0}^d4^j\le2^{2d+1}\).

In either phase we will use \(P_0\) different suffixes, each of cost
at most \(b_0\) and with at most \(K\) pairs of syllables. Choose their
order to avoid merging at the join with \(\mathcal U\).
By \eqref{qt:rough},
\[
 K\le k\le4u(n+2\eta)\le4u\chi_i(n_0+2\eta).
\]
Each suffix has length at most \(KB_0\) and at most \(2K\) syllables.
The reduced quotient of any two extended words then satisfies
\[
 \begin{aligned}
 2d_i+2KB_0&\le 2d_i+8u\chi_i(n_0+2\eta)B_0\le d_{i+1},\\
 2f_i+4K&\le 2f_i+16u\chi_i(n_0+2\eta)\le f_{i+1},
 \end{aligned}
\]
by \eqref{qt:cutoffs} and \(\chi_{i+1}\ge2\chi_i\). The same cutoffs
hold for quotients of the original words and of the suffixes alone.
In particular the matrix map is injective on the family of suffixes,
since a collision gives a short relation even without a height bound
on the suffixes themselves.

Choose the suffixes and \(w\) so that each extended word has height
at most \(2^w\). Use the first partition of Lemma~\ref{qt:boxes}
to label the extensions. Cauchy--Schwarz gives at least
\(2^{2K}P_0^2/Z(w)\) ordered pairs of equally labelled extensions
\(((u_1,v_1),(u_2,v_2))\) with \(u_j\in\mathcal U\) and \(v_j\)
a suffix. We need to retain at least half this many with \(u_1\ne u_2\).

\paragraph{The first \(I\) rounds.}
Set \(\ell=\lfloor K/E\rfloor\) and \(b_0=\ell\).
If \(\ell=0\), take \(n_1=n_2=n\). The inclusion
\(\mathcal F_i(n)\subseteq\mathcal F_{i+1}(n)\) suffices since
\(gk/E\le g+(2+\log d)/8\le E_i\) by \eqref{qt:class}.
Otherwise \(K\ge E\ge72\). Use \(\mathcal A_\ell\) from
Lemma~\ref{qt:firstsuffix} and put \(w=4+D+2\ell\).
Since \(H([u_j])\le10\), \eqref{qt:firstgain} gives the required
height bound and
\begin{equation}\label{qt:choice1}
 w\le4+2(R_0+1)\ell\le4+K/4,\qquad
 \log P_0\ge w-4+g\ell-\log(2R_0\ell).
\end{equation}
In particular \(\log Z(w)+1\le12+K/2+\log K\le K\).
The at most \(2^K P_0^2\) pairs with \(u_1=u_2\) therefore account
for at most half the lower bound.

\paragraph{The last \(J\) rounds.}
Set \(b_0=0\) and take
\begin{equation}\label{qt:choice2}
 w=\qtfloor{\frac{K-\log(K+1)-2C-25}{1-\beta}},
 \qquad W=w-C-4 .
\end{equation}
If \(W\le0\) then \(K\le\log(K+1)+3C+30\), whence
\(k\le3C+34+2\log d\) by \eqref{qt:class}. Taking \(n_1=n_2=n\)
works again, since \(\beta\le1/2\) gives \(\alpha-1\le1\).

For \(W\ge1\) take \(\mathcal D_W\) from
Lemma~\ref{qt:secondsuffix}. There are fewer than \(W/2+M\le K\)
pairs of syllables per suffix, because \(w\le2K\) and \(C\ge2M\).
The height of each extension is at most \(10\cdot 2^{W+C}\le2^w\).
By \eqref{qt:secondgain} and \(\log w\le1+\log(K+1)\) we have
\begin{align*}
 \log Z(w)+15-\log P_0
 &\le (1-\beta)w+19+\log(K+1)+(1+\beta)(C+4)\\
 &\le K .
\end{align*}
When \(u_1=u_2\), an equal label implies that \([v_2^{-1}v_1]\)
is an integral matrix of height at most \(10\). Its entries lie
in \([-5,5]\), giving at most \(11^4<2^{14}\) choices. For fixed
\(u_1,v_2\) each choice determines at most one \(v_1\), by injectivity
on suffixes. Thus at most \(2^{14}2^K P_0\) pairs are discarded.
Since \(Z(w)\le2^{K-15}P_0\), this is at most half the lower bound.

\paragraph{Accounting for the lost prefix.}
For each remaining pair write \(u_1=xy_1,\ u_2=xy_2\) with \(x\)
the longest common prefix in letters. Group the pairs by \(|x|\)
and \(a_0=\nu(x)\). As \(0\le a_0\le|x|<d'\le d\), there are at
most \(d^2\) classes. A largest class has size at least
\begin{equation}\label{qt:pairlower}
 \frac{2^{2K}P_0^2}{2Z(w)d^2}.
\end{equation}
Within this class consider the quotient word
\[
 Y=v_2^{-1}y_2^{-1}y_1v_1 .
\]
Both \(y_j\) are nonempty, have the same letter length, and start
with distinct letters. Thus no letters cancel in the middle, and the
outer joins involve different generators. This is a reduced word of
height at most \(10\) by the equal labels. From the two ends we can
recover \(v_2^{-1}\) and \(v_1\), either by counting \(2\ell\) syllables
or by the stopping rule in Lemma~\ref{qt:secondsuffix}. Splitting the
remaining word into two equal letter lengths recovers \(y_2^{-1}\)
and \(y_1\), even if syllables merged in the middle. By
\eqref{qt:cut} the cost of \(Y\) is at most
\(n_2=2(n+\eta-a_0)+2b_0\).

For a fixed \(Y\) only \(x\) can vary. Partition its possibilities
again, this time by the transpose labels of \([u_1]\) in
Lemma~\ref{qt:boxes}, using at most \(Z(4)=2^{13}\) classes.
Within each nonempty class take a reference prefix \(x_0\) and set
\(u_0=x_0y_1\). The map
\[
 x\longmapsto X_x=\qtred(xx_0^{-1})=\qtred(u_1u_0^{-1})
\]
is injective by cancellation in the free group. The first expression
gives cost at most \(n_1=2a_0\), and the second gives height at most
\(10\) and the required length bounds. Thus prefix multiplicity is
bounded by the size of a second family of small matrices.

Indeed \eqref{qt:cut} gives \(0\le a_0\le n+\eta\), so that the
two budgets are nonnegative and
\[
 n' = n+\eta+b_0,\qquad n_j+2\eta\le2(n+2\eta)+2b_0 .
\]
In the first phase \(2b_0\le 2k/E\le n+2\eta\) by
\eqref{qt:rough} and \(E\ge8u\). In the second phase \(b_0=0\).
This verifies the individual cutoffs, using respectively
\(\chi_{i+1}/\chi_i=3\) and \(2\), and the bound on \(n'\).

The number in \eqref{qt:pairlower} is at most
\(2^{13}|\mathcal F_{i+1}(n_1)|\,|\mathcal F_{i+1}(n_2)|\), so
\begin{equation}\label{qt:rawgain}
 2k'\ge 2K+2\log P_0-2w-17-\log w-2\log d .
\end{equation}
For the first phase \eqref{qt:choice1}, \(2R_0\ell\le K\), \(w\le K\)
and \eqref{qt:class} give
\begin{align*}
 2k'&\ge 2K+2g\ell-25-3\log(K+1)-2\log d\\
    &\ge (2+2g/E)k-2g-37-8\log d .
\end{align*}
For the second phase put \(\gamma=2\beta/(1-\beta)\le2\).
Then \eqref{qt:choice2} implies
\[
 2\beta w\ge\gamma(K-\log(K+1)-2C-25)-2\beta .
\]
Using \eqref{qt:secondgain} in \eqref{qt:rawgain}, followed by this
bound and \eqref{qt:class}, gives
\begin{align*}
 2k'&\ge 2K+2\beta w-2(1+\beta)(C+4)-17-\log w-2\log d\\
    &\ge (2+\gamma)K-7C-81-3\log(K+1)-2\log d\\
    &\ge (2+\gamma)k-7C-95-9\log d .
\end{align*}
Here \(2+\gamma=2\alpha\), and both losses are at most \(2E_i\).
This proves \eqref{qt:branchbounds}.
\end{proof}

\subsection{Averaging the two budgets and terminating the argument}

\begin{proof}[Proof of Theorem~\ref{qt:finite}]
Continue under the assumption that no word meets \eqref{qt:certificate}.
Starting with \((0,n_0)\), apply Lemma~\ref{qt:branch} at each node
until level \(N\). Retain nodes with multiplicity even when their
budgets agree. Let \(\bar n_i\) and \(\bar k_i\) be the arithmetic
means of \(n\) and \(k_i(n)\) over the nodes at level \(i\). The two
inequalities at each phase in \eqref{qt:branchbounds} are affine, so
they hold also for the corresponding level means.

We first control the total loss. Since \(u/2\le g\le u\), we have
\[
 \ln(1+g/E)\ge \frac{g}{E+g}\ge \frac{u}{18V_0}.
\]
Also \(h+1\le82\sqrt t\), and hence
\(\ln(128u^2(h+1))\le(14+5u/2)\ln2\le12u\).
Using \(\tau\le7\), \(\ln\alpha\ge2/z\), and
\(V\ge\max(V_0,z,\eta)\), we obtain
\begin{equation}\label{qt:rounds}
 I\le217V_0,\qquad J\le (z/2)\ln\tau+1\le2z,\qquad
 N\le220V .
\end{equation}
In particular \(\eta N\le220V^2\le r\).
Since \(n_0+2\eta\le4(h+1)r\) and \(V\ge9\), we get
\begin{align*}
 \log(n_0+2\eta)&\le32+u/2+2\log V,\\
 \log\bigl(u(n_0+2\eta)B_0\bigr)&\le32+5u/2+R+2\log V\le8V,\\
 \log d_i&\le2+3i+8V\le669V.
\end{align*}
The last inequality uses \(\chi_i\le2^{2i}\) and \(1+4i\le4\cdot2^i\).
It follows that \(E_i\le3400V\), whence
\begin{equation}\label{qt:loss}
 \sum_{i=0}^{N-1}E_i\le748000V^2<r/8.
\end{equation}

By Lemma~\ref{qt:start}, \(\bar k_0\ge7r/16\).
In the first phase \eqref{qt:branchbounds} and \eqref{qt:loss} imply
\[
 \bar k_I\ge(1+g/E)^I\left(\bar k_0-\sum_{i<I}E_i\right)
 \ge (1+g/E)^I r/4\ge32u^2(h+1)r .
\]
The same recurrence gives
\(g\bar k_i/E\le\bar k_{i+1}-\bar k_i+E_i\).
Summing over the first phase and using \(\sum E_i<\bar k_0\) bounds
the total extra average cost by
\(\sum_{i<I}\bar k_i/E\le\bar k_I/g\).
The second phase uses only integral suffixes. We obtain
\begin{equation}\label{qt:endmeans}
 \bar n_N\le n_0+\eta N+\bar k_I/g,\qquad
 \bar k_N\ge\alpha^J(\bar k_I-r/8)\ge\tau(\bar k_I-r/8).
\end{equation}
On the other hand \eqref{qt:sharp} averaged over the final level gives
\begin{align*}
 \bar k_N
 &\le \frac{2u+1}{g}\bar k_I+(2u+1)(n_0+\eta N)+11+\log(1+u)\\
 &\le \frac{2u+1}{g}\bar k_I+16u(h+1)r\\
 &\le \left(\frac{2u+1}{g}+\frac1{2u}\right)\bar k_I .
\end{align*}
For the middle inequality we used \(n_0+\eta N\le(4h+1)r\) and
\(u\ge1\). Since \(\tau r/8\le7r/8<\bar k_I/(2u)\), this contradicts
\eqref{qt:endmeans}. This proves the finite bounds.
\end{proof}

\subsection{Uniform asymptotics}

\begin{proof}[Proof of Theorem~\ref{qt:uniform}]
The local estimates give
\begin{equation}\label{qt:divisor}
 \tau_0(t)\prod_{p\mid t}(1-1/p)\le\Delta(t)\le\tau_0(t)=t^{o(1)} .
\end{equation}
For the last equality fix \(\epsilon>0\). For sufficiently large primes
\(p\) we have \(e+1\le2^e\le p^{\epsilon e}\). For each of the remaining
finitely many primes,
\(\sup_{e\ge0}(e+1)p^{-\epsilon e}<\infty\), giving
\(\tau_0(t)\le C_\epsilon t^\epsilon\).
Moreover \(\liminf_{t\to\infty}\Delta(t)\ge2\).
Along a sequence on which the largest prime factor \(P\) tends to
infinity, its factor alone is greater than \(2(1-1/P)\).
Along a sequence with bounded prime factors the largest exponent
tends to infinity and so does \(\Delta(t)\). Any sequence tending to
infinity has a subsequence of one of these two types.

Take \(M=u^2+2\) and \(n=2M-4\).
Lemmas~\ref{qt:local} and~\ref{qt:growth} give
\begin{align}
 0\le\log\frac{\Delta(t)}{D_M(t)^{1/(2M)}}
 &\le \frac1{2M}\sum_{p^e\parallel t}
 \log\left(\frac{2n(ne+1)\lambda_{p,e}^4}{\delta_p^2}\right)
 \nonumber\\
 &=O\left(\frac{u\log(2u)}{M}\right)=o(1).
 \label{qt:uniformgain}
\end{align}
Here the number of prime divisors and each \(e\) are at most \(u\),
while \(\lambda_{p,e}<e+1\) and \(\delta_p\ge1/2\).
Consequently \(b_*=(1+o(1))X+O(1)\). To check uniformity at small
numerators, observe that
\[
 (s^2/t)^{1/4}=X\Delta(t)t^{-1/4}=o(X).
\]
If \(s\le u^2\) then \(b_*\le\lceil\sqrt{s}\rceil\le u\), and for
\(s>u^2\) we have \(v\ge2\log u\). These estimates and
\eqref{qt:rounds} give
\[
 R_0=o(X)+O(u),\qquad I=o(X)+O(u).
\]
Since \(v\le u+2\) and \(\log\tau_0(t)=o(u)\) by
\eqref{qt:divisor}, the definition of \(g\) gives \(g/u=1+o(1)\)
and \(\tau=2+o(1)\).

From \eqref{qt:cutoffs} and \eqref{qt:rounds} we have
\begin{align}
 \log(2d_N)&\le I\log3+J+R+O(u+\log V),\label{qt:dexp}\\
 \log(2f_N)&\le I\log3+J+O(u+\log V).\label{qt:fexp}
\end{align}
Indeed \(\chi_N=3^I2^J\), \(N\le220V\), and
\(\log(n_0+2\eta)=O(u+\log V)\). For fixed \(y\),
\begin{align*}
 z&=(1/y+o(1))X+O_y(u),\\
 R&\le\left(\frac{\log(1/(1-y))}{2y}+o(1)\right)X+O_y(u).
\end{align*}
These bounds imply \(\log V=O_y(u)\). Apply \eqref{qt:dexp} with
the estimate for \(J\) in \eqref{qt:rounds} to get \eqref{qt:length}.
For syllables choose instead \(y=u/(u+1)\). Then
\(z=(1+o(1))X+O(u)\) and \(\log V=O(u)\) still holds, since the
extra factor \(\log(u+1)\) in the bound on \(R\) enters only through
\(\log V\) in \eqref{qt:fexp}. This gives \eqref{qt:syllables}.
Finally \(s<4t\) and \(\liminf\Delta(t)\ge2\) imply
\(X\le(1+o(1))\sqrt t\), proving the stated worst-case estimates.
\end{proof}

\begin{remark}[Parameter choices]\label{qt:choices}
Let \(\omega(t)\) be the number of distinct prime factors of \(t\).
One can also take
\[
 M=2+\omega(t)\qtceil{\log(u+1)}^2 .
\]
For \(t\ge2\) this gives \(M\ge3\), \(\log M=O(\log(2u))\), and the
sum divided by \(2M\) in \eqref{qt:uniformgain} is
\(O(\omega(t)\log(2u)/M)=o(1)\). Thus the same leading constants
hold. A fixed \(M\) suffices for the finite theorem. Along prime
denominators tending to infinity, however, the length-two transitions
in \eqref{qt:transition} have weight tending to zero, while the
length-one transitions have increments \(1,-1\) and weights tending
to one. With \(M\) fixed, \(D_M(t)\) therefore tends to the number
\(\binom{2M}{M}/(M+1)\) of nonnegative walks from zero to zero in
\(2M\) unit steps. This count follows by reflecting the initial
segment up to the first visit to \(-1\) in each excluded walk.
Its \(2M\)-th root is strictly less than two.

There is a small further improvement in the letter-length constant
by varying \(y\). The sign of \(c'(y)\) is the sign of
\[
 y/(1-y)+\ln(1-y)-(\ln 2)^2 ,
\]
a strictly increasing function. For example,
\(c(57/100)<1.676087\). This numerical inequality can be checked with
rational arithmetic by using, for \(x>1\) and \(v_x=(x-1)/(x+1)\),
\[
 0\le\ln x-2\sum_{j=0}^{m-1}\frac{v_x^{2j+1}}{2j+1}
 \le \frac{2v_x^{2m+1}}{(2m+1)(1-v_x^2)} .
\]
The estimate follows by integrating the geometric series, and
\(m=20\) suffices for \(x=2\) and \(x=100/43\).
\end{remark}

\subsection{A finite search for the least continuant degree}

Restore either sign of \(q\), choose \(\xi\) with \(\xi^2=-q\), and
let \(n_1,\ldots,n_k\) be nonzero integers. We use the polynomials
\[
 K_{-1}(X)=0,\qquad K_0(X)=1,\qquad
 K_j(X)=n_jX K_{j-1}(X)-K_{j-2}(X).
\]
Write \(m(q)\) for the least positive \(k\) for which some such list
satisfies \(K_k(\xi)=0\). This is the minimal \(u\)-degree in
\cite[Definition 6.1]{cjkl}, where the variable \(u\) corresponds to
our \(\xi\). Finiteness of the lists at minimal degree and a decision
procedure for a prescribed minimal degree are given in
\cite[Theorems B and C]{cjkl}. For the rational parameters under
consideration we give explicit cutoffs for both the degree and all
entries of the lists.

\begin{proposition}\label{qt:degree}
With the parameters of Theorem~\ref{qt:finite} there is a list of
odd length \(k\le2f_N-1\) with \(K_k(\xi)=0\) and
\(\sum_{i=1}^k|n_i|\le2d_N-1\). In particular \(m(q)\le2f_N-1\).
For \(k=m(q)\), every list realizing this minimum satisfies
\begin{equation}\label{qt:coefficient}
 \max_{1\le i\le k}|n_i|\le H_k^{\,2^{k-1}},
 \qquad H_k=2^{k-1}\max(s,t)^{\lfloor k/2\rfloor}.
\end{equation}
\end{proposition}

\begin{proof}
Cyclically reduce the nontrivial relation from
Theorem~\ref{qt:finite}. It remains nontrivial in the free group and
cannot be a pure power, since both matrices have infinite order.
Rotate at a syllable boundary, combining syllables at the cyclic join
when needed. The result has the form
\[
 b^{n_1}a^{n_2}\cdots b^{n_{2l-1}}a^{n_{2l}},
 \qquad 2l\le2f_N,\qquad \sum_{i=1}^{2l}|n_i|\le2d_N .
\]
Indeed cyclic reduction and combining the end syllables do not increase
either count. With \(M_i=\begin{pmatrix}i\xi&-1\\1&0\end{pmatrix}\)
and \(D=\operatorname{diag}(1/\xi,1)\) one has
\[
 D^{-1}B^i A(q)^jD
 =\begin{pmatrix}1&i\xi\\0&1\end{pmatrix}
  \begin{pmatrix}1&0\\-j\xi&1\end{pmatrix}=-M_iM_j .
\]
Hence \(M_{n_1}\cdots M_{n_{2l}}=(-1)^l I_2\).
The first row of the product of the first \(j\) matrices is
\((K_j(\xi),-K_{j-1}(\xi))\), by the recurrence. Thus
\(K_{2l-1}(\xi)=0\) and deleting the final nonzero exponent gives
the desired bounds.

For the coefficient bound use the normalization
\(\widehat D_j=\xi^{-j}K_j(\xi)\). The earlier recurrence satisfies
\(D_j=q^{\lfloor j/2\rfloor}\widehat D_j\) by \eqref{co:change}.
The rational numbers \(\widehat D_j\) satisfy
\[
 \widehat D_0=1,\qquad \widehat D_1=n_1,\qquad
 \widehat D_j=n_j\widehat D_{j-1}+q^{-1}\widehat D_{j-2}.
\]
On the path with consecutive vertices \(1,\ldots,k\), let
\(\operatorname{end}(F)\) be the endpoints of a matching \(F\).
According as the last vertex is unmatched or matched to its predecessor,
the recurrence gives
\begin{equation}\label{qt:matching}
 \widehat D_k=\sum_F q^{-|F|}\prod_{i\notin\operatorname{end}(F)} n_i ,
\end{equation}
summing over all matchings including the empty one.

Now fix a list of minimal length \(k=m(q)\). Sort its absolute
values as \(b_1\le\cdots\le b_k\), retaining their original positions.
For \(0\le j<k\), let \(S\) be the positions of the largest \(k-j\)
entries in this ordering. In \(s^{\lfloor k/2\rfloor}\widehat D_k\) the terms
of \eqref{qt:matching} containing every variable indexed by \(S\)
sum to
\[
 \left(\prod_{i\in S} n_i\right)
 s^{\lfloor k/2\rfloor}\prod_{I} \widehat D_{|I|}\bigl((n_i)_{i\in I}\bigr),
\]
where \(I\) runs through the components remaining after the vertices
of \(S\) are deleted. Every component has length less than \(k\).
By minimality all these factors are nonzero, and the coefficient
multiplying \(\prod_{i\in S}n_i\) is an integer since
\(s^{\lfloor k/2\rfloor}\) clears the denominators in the matching
sum. The absolute value of this part is at least
\(\prod_{i\in S}|n_i|\).

Every remaining term omits at least one factor of absolute value
at least \(b_{j+1}\). Its coefficient after clearing denominators has
absolute value at most \(\max(s,t)^{\lfloor k/2\rfloor}\), and there
are at most \(2^{k-1}\) matchings. Since the whole sum is zero,
\[
 \prod_{i\in S}|n_i|
 \le H_k\,\frac{\prod_{i=1}^k b_i}{b_{j+1}},\qquad
 b_{j+1}\le H_k\prod_{i=1}^j b_i .
\]
Induction yields \(b_i\le H_k^{2^{i-1}}\), proving
\eqref{qt:coefficient}.
\end{proof}

For each \(k=1,\ldots,2f_N-1\) in increasing order, enumerate the
lists with \(1\le |n_i|\le H_k^{2^{k-1}}\) and test \(\widehat D_k=0\) in
rational arithmetic. Proposition~\ref{qt:degree} ensures that the
first successful degree is exactly \(m(q)\). The odd witness in
the proposition need not have minimal degree, so both parities are
included in the search. A relation itself can also be found by
enumerating reduced words of letter length at most \(2d_N\).
These finite searches give no termination guarantee for a particular
greedy rule or for a prescribed matrix membership test.
\endgroup

\par\bigskip
\markboth{Verification}{}
\phantomsection
\addcontentsline{toc}{section}{Verification}
\noindent\chapterline
\minorheading{Verification of the laws and the estimates}
\noindent
The formalization uses Lean 4.35.0 and Mathlib v4.35.0. The
\href{\LUProject/blob/07ba67bd29e89681d6d0872b249773ffd6c35690/two-parabolic-groups/Palomar/Laws/Challenge.lean}{three original comparison statements}
are \code{splitLaw} for rational lists, \code{polynomialLaw} for
a nonzero polynomial at order one and \code{lengthWindow} for
the linear bounds at positive orders. The word is quantified before
the ring and the square-zero pair. We retain the content of the polynomial.

\minorheading{From the paper to Lean}
\noindent
The \href{\LUProject/blob/main/uniform-relations/THEOREMS.md}{theorem index}
matches all 22 numbered results and two remarks to entries in
\href{\LUProject/blob/main/uniform-relations/lean/CheckVolumeTwo.lean}{\code{CheckVolumeTwo.lean}}.
The audit checks 241 declarations, including intermediate steps.
The names below are relative to \code{PaperII}.

\smallskip\noindent
\textbf{Two tests.}
For Theorems~\ref{sim:joint} and~\ref{sim:linear},
\code{Joint.same\_word} and \code{Joint.sharp\_window}
keep both polynomial divisibilities on the same word.
For the universal law,
\code{powerTest} applies the order-one criterion to \(P^m\).
The test in \code{singleTest} uses the four coefficient conditions
over the integral polynomial ring. In Theorem~\ref{un:growth},
\code{shortestLength} gives an attained minimum,
\code{degreeBound} treats positive degree and
\code{constantMinimum} covers nonunit constants.

\minorheading{How to compare the statements}
\noindent
The law at positive order in \ref{un:growth} is uniform in the
ring and in the evaluation of the generators. The simultaneous
relation in \ref{sim:joint} instead uses a finite set of rational
parameters. Its length estimate starts with an order-one
relation. In reading the types, one must keep the coefficient
ring and the order of these choices fixed. The two versions
of the shortest-length question therefore have separate
formal statements.

\clearpage
\markboth{Verification and references}{}
\noindent\chapterline
\minorheading{The quantitative argument}
\noindent
\textbf{Counting and recovery.}
For Lemma~\ref{qt:growth}, \code{Paths.growth} uses the same
pairing of half-walks as the text. The steps are
\code{Paths.free\_square}, \code{Paths.centered} and
\code{Paths.rotation}. The conditional completion probabilities
in \code{Columns.completion\_period} allow the residue class to
depend on the prefix. For \ref{qt:grid} and~\ref{qt:branch},
\code{Quota.Data.full\_grid} and \code{Quota.Data.full\_branch}
pass from the subfamilies used in recovery to all words satisfying
the four cutoffs. The assumption that no short witness exists is
discharged in \code{Quota.finite}.

\smallskip\noindent
\textbf{Uniformity.}
The denominator threshold in \code{Quota.uniform\_minima}
is independent of numerator and sign. The two minima in
Theorem~\ref{qt:uniform} may be attained by different words.
See also \code{Quota.worst\_case} and \code{Digits.ranked\_bound}.
The computations in \ref{qt:examples} are checked by
\code{Packed.first\_example} and \code{Packed.second\_example}.
The fixed-order limit and the strict numerical comparison in
\ref{qt:choices} are \code{CatalanLimit.at\_primes} and
\code{Choices.decimal}.

\minorheading{Reproduction}
\noindent
In \href{\LUProject/tree/main/uniform-relations/lean}{\code{uniform-relations/lean}}, run
\code{lake exe cache get}, \code{lake build} and
\code{lake env python3 verify.py}. Compare the types in the audit
with the statements here. The permitted axioms are
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
Agreement between the definitions and the text requires mathematical review.
\par\bigskip
\phantomsection
\addcontentsline{toc}{section}{References}

\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup
\end{document}